\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,fancyhdr}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,61,92}
\definecolor{pine}{RGB}{12,94,82}
\usepackage[colorlinks,linkcolor=ink,citecolor=pine,urlcolor=ink,
  bookmarksnumbered=true,pdfauthor={Kun He and Wenjie Jian},
  pdftitle={The generalized Nagao conjecture and Frobenius averages in fibrations}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\bk}{\bar k}
\newcommand{\bK}{\overline K}
\newcommand{\cX}{\mathcal X}
\newcommand{\cV}{\mathcal V}
\newcommand{\cH}{\mathcal H}

\newcommand{\eps}{\varepsilon}
\newcommand{\halfplane}{\Re s>\tfrac12}
\newcommand{\fin}{\mathrm{fin}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\avg}[1]{\langle #1\rangle_\Gamma}
\newcommand{\an}{\mathrm{an}}
\newcommand{\tb}{\mathrm{tb}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Alb}{Alb}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator*{\Res}{Res}
\DeclareMathOperator{\Spec}{Spec}
\title{\vspace{-1.1em}\LARGE\bfseries The generalized Nagao conjecture and\\[2pt]
  Frobenius averages in fibrations}
\author{Kun He\\[-1pt]\small Renmin University of China\\[-1pt]
  \small\href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}
  \and Wenjie Jian\\[-1pt]\small Beijing Institute of Technology\\[-1pt]
  \small\href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For a fibration over a number field, two averages of Frobenius traces on its
fibers predict the Mordell--Weil rank of the generic Picard variety modulo
the constant part and the rank of the generic N\'eron--Severi group.
We prove both predictions of Hindry, Pacheco and Wazir for proper flat
fibrations of smooth projective varieties with geometrically integral
generic fiber. Each prime sum has a power-saving error, and the prime
series continue meromorphically to $\Re s>1/2$ in a common normalization.
For geometrically integral bases, restricting primes by Frobenius class
in a fixed finite Galois extension recovers the characters of both groups
after extension of constants. We isolate two subquotients
of the second cohomology of the total space and apply the dyadic
Mumford--Tate comparison and OpenAI's prime trace estimates.
For geometrically integral bases of positive dimension, changing the
denominator to the point count introduces a correction from the Albanese
variety. Omitting the constant trace changes the first residue by a term
involving the Rosati involution and the rank of the constant part.
\end{abstract}

\section{Introduction}\label{sec:intro}

For an elliptic curve $E$ over $\Q(T)$, fix an integral Weierstrass
equation and count points on its reductions as $T$ ranges over $\F_p$.
Write $a_p(E_t)=p+1-\#E_t(\F_p)$ at smooth
parameters and put $a_p(E_t)=0$ at the remaining parameters, following
\cite[Introduction]{RS}.
Nagao's question \cite[\S3, pp.~213--214]{Nagao94} concerns the identity
\begin{equation}\label{eq:nagao}
 \lim_{x\to\infty}\frac1x\sum_{p\le x}
 \left(-\frac1p\sum_{t\in\F_p}a_p(E_t)\right)\log p
 =\rk E(\Q(T)).
\end{equation}
The rank on the right counts independent sections. The average on the
left uses only point counts over finite fields. We obtain
\eqref{eq:nagao} for elliptic curves with zero $\Q(T)/\Q$-trace, with
a power saving before division by $x$. The distinction between the
generic rank and averages of ranks at integer parameters is essential
here. The latter problem, discussed for instance in
\cite[\S5]{KM}, involves a different order of averaging.

Two features emerge in higher dimension. A constant abelian variety in
the Picard variety contributes traces of size up to $q^{1/2}$ at a
place of norm $q$. Once these traces are removed, the remaining first
trace average is bounded. At precisely this scale the second cohomology
of the fibers also contributes. Counting the points of the total space
determines the \emph{sum} of the two normalized averages. To read off
the two ranks separately, one must also identify the contribution that
survives restriction to the generic fiber.

\subsection{Two averages and two characters}\label{sec:setup}
Let $k$ be a number field and
$f\colon\cX\to Y$ a proper flat surjective morphism of smooth projective
geometrically integral $k$-varieties. Let $K=k(Y)$ and assume the generic
fiber $X/K$ is geometrically integral. It is smooth by generic smoothness.
Set $m=\dim Y$, $d=\dim X$ and $n=m+d$. We first take $m,d\ge1$.
\Cref{sec:constants} treats dimension zero and the scalar formulas for a
connected base with a larger field of constants. Write
\[
 C=\Pic^0_{X/K},\qquad B=\operatorname{Tr}_{K/k} C,\qquad
 \tau\colon B_K\longrightarrow C .
\]
Here $\tau$ is the trace map. It is injective in this setting, and we
suppress it in quotients. For a field $F$ between $K$ and $\bK$ write
$\NS(X/F)$ for the subgroup of $\NS(X_{\bK})$ represented by divisors
over $F$. Put
\[
 r=\rk(C(K)/B(k)),\qquad \rho=\rk\NS(X/K).
\]

Fix a finite exceptional set $S$ of finite places of $k$, containing
the places above $2$ and those of bad reduction of the data. We enlarge
$S$ finitely when needed. Write $q_v=\#\kappa(v)$, and use the same
letters for varieties and their good reductions when the field is clear.
All sums over $v$ omit $S$. Use geometric Frobenius $F_v$ on
\'etale cohomology, and write $\sigma_v=F_v^{-1}$ for arithmetic
Frobenius. We use $\Q_2$-coefficients and fix an isomorphism
$\overline{\Q}_2\simeq\C$ for interpreting traces. For a fiber $Z$ over
$\kappa(v)$ let $a_v(Z)$ and $b_v(Z)$ be the traces of $F_v$ on
$H_c^1(Z_{\overline{\kappa(v)}})$ and $H_c^2(Z_{\overline{\kappa(v)}})$.
This convention includes singular fibers. For proper $Z$ these are
ordinary cohomology groups. Define
\begin{align}
 A_v&=q_v^{-m}\sum_{y\in Y_v(\kappa(v))}a_v(\cX_y),&
 B_v&=q_v^{-m}\sum_{y\in Y_v(\kappa(v))}b_v(\cX_y),\label{eq:avg}\\
 u_{1,v}&=-A_v^*=a_v(B)-A_v,&
 u_{2,v}&=B_v/q_v. \label{eq:coeff}
\end{align}
In particular $B_v$ denotes a number. The variety $B$ occurs in $a_v(B)$.

For a finite Galois extension $l/k$ with group $\Gamma$, omit its
ramified places and let $g_v$ be the class of $\sigma_v$ in $\Gamma$.
The two rational $\Gamma$-modules of interest are
\[
 M_1(l)=\big(C(Kl)/B(l)\big)\otimes\Q,\qquad
 M_2(l)=\NS(X/Kl)\otimes\Q .
\]
We use the natural action on points and divisors. For a complex class
function $b$ on $\Gamma$ and a representation $M$, put
\[
 \avg{b,M}=\frac{1}{|\Gamma|}\sum_{g\in\Gamma} b(g)\Tr(g\mid M).
\]
There is no conjugation in this notation.

\begin{theorem}[Generalized Nagao averages]\label{thm:main}
For $i=1,2$ the numbers $u_{i,v}$ are bounded. Fix $l/k$ and $b$ as
above and set $h_i=\avg{b,M_i(l)}$. For some $\delta>0$,
\begin{equation}\label{eq:sharp}
 \sum_{q_v\le x} b(g_v)u_{i,v}\log q_v
       =h_i x+O(x^{1-\delta}).
\end{equation}
For every $\psi\in C_c^\infty(\R)$ and every $\eps>0$,
\begin{equation}\label{eq:smooth}
 \sum_v b(g_v)u_{i,v}\frac{\log q_v}{q_v}
              \psi\big(\log(q_v/x)\big)
    = h_i\int_\R\psi(t)\,dt+O_{\psi,\eps}(x^{-1/2+\eps}).
\end{equation}
Moreover, the function
\begin{equation}\label{eq:series}
 \sum_v b(g_v)u_{i,v}\frac{\log q_v}{q_v^s}
       -\frac{h_i}{s-1},
 \qquad \Re s>1,
\end{equation}
extends holomorphically to $\halfplane$. Constants may depend on the
fibration, $S$, $l/k$ and $b$. The exponent in \eqref{eq:sharp} can be
chosen for both indices and all $b$ on the fixed group.
\end{theorem}

An admissible range of exponents in terms of the second Betti number
of $\cX$ is given in \eqref{eq:delta}.
For the trivial extension and $b=1$ we have $(h_1,h_2)=(r,\rho)$.
For a conjugacy class $\mathcal D$ with representative $g$ we obtain
$|\mathcal D|\Tr(g\mid M_i(l))/|\Gamma|$ by using its indicator.
Taking $b=\overline{\chi_\pi}$ gives the multiplicity of the individual
irreducible complex representation $\pi$ in $M_i(l)_\C$.

We use the labels of Hindry, Pacheco and Wazir (HPW)
\cite[pp.~3--5]{HPW}. The first coordinate gives $N_{\an}$ and
$N_{\tb}$. For the second one, replacing $s$ by $s-1$ in the prime
series gives
\[
 \Res_{s=2}\sum_v B_v\frac{\log q_v}{q_v^s}=\rho ,
 \qquad
 \sum_{q_v\le x}\frac{B_v}{q_v}\log q_v=\rho x+O(x^{1-\delta}).
\]
These are $T_{\fin}$ and its Tauberian version. Addition in the common
variable of \eqref{eq:series} gives $M_{\an}$ with residue $r+\rho$
and the corresponding sharp sum. A zero residue here means holomorphy.
For an elliptic surface with zero trace, one can omit the fiber at
infinity and the bounded number of exceptional parameters of a fixed
Weierstrass equation at a cost $O(p^{-1/2})$ per prime, as shown in
\cref{sec:counts}. This gives \eqref{eq:nagao}.

\subsection{Two changes of normalization}\label{sec:changes}
Write $J=\Alb_Y$ and $\Hom^0=\Hom\otimes\Q$, with the same superscript
convention for endomorphisms. Choose a $k$-polarization of $B$ and
denote its Rosati involution by $\dagger$. Set
\[
 \tau_B=\Tr(\dagger\mid\End^0_k B),
 \qquad \tau_0=0 .
\]
The effect of changing the denominator is already visible for the
projection $E\times E\to E$ over $\Q$. Dividing by the number of points
of the base gives exactly $a_p(E)$, so the reduced coefficient vanishes
at every good prime. Yet the identity map of $E$ gives a section
independent of all constant sections.

\begin{theorem}[Normalization formulas]\label{thm:changes}
Assume $Y$ is geometrically integral and $m\ge1$.
\begin{enumerate}
\item Replace $q_v^m$ in \eqref{eq:avg} by $\#Y_v(\kappa(v))$, omitting
the finitely many zero denominators. Keep the subtraction in
\eqref{eq:coeff}. Then \cref{thm:main} holds with $h_1$ replaced by
\[
 h_1-\avg{b,\Hom_l^0(J_l,B_l)}
\]
and $h_2$ unchanged. In particular the scalar first mean becomes
$r-\dim_\Q\Hom^0_k(J,B)$.
\item Keep $q_v^m$ and omit the subtraction. With $b=1$ the prime series
for $-A_v$, initially absolutely convergent for $\Re s>3/2$, extends
meromorphically to the union of $\Re s>1$ and a disk about $1$, with
\begin{equation}\label{eq:raw}
 \Res_{s=1}\sum_v(-A_v)\frac{\log q_v}{q_v^s}
      =\rk C(K)-\frac{\tau_B}{2}.
\end{equation}
\end{enumerate}
\end{theorem}

These changes occur in \cite[Remarks 1.6--1.7]{HPW} and
\cite[\S2, pp.~279--281]{HP}. All references to numbered assertions of
HPW in this paper concern arXiv version~2. In \cref{sec:normal} we also
compare the product in \cite[(1.10)]{HPW} with the product over all
closed points. The former can have a half-integral logarithmic
residue. We make no assertion of a sharp prime mean for the unreduced
coefficient in \eqref{eq:raw}.

\subsection{Prior work and method}
Nagao introduced the limit in the search for curves of high rank
\cite{Nagao94}. Rosen and Silverman
\cite[Theorem 1.3]{RS} deduced its analytic form for non-split elliptic
surfaces from the Tate conjecture for the surface, obtained the sharp
limit with additional nonvanishing on $\Re s=2$, and proved both forms
for rational elliptic surfaces. Wong \cite[Theorem 1]{Wong} treated
higher-genus fibrations of surfaces under the Tate conjecture for the
surface, with zero trace and a condition on fiber multiplicities.
Wazir \cite[Theorems 1.1 and 1.2]{Wazir} studied combined residues
under Tate hypotheses, including fibrations with trivial trace, a
section and a rational point on the total space. Hindry and Pacheco
\cite[Theorem 1.3]{HP} supplied the trace correction for Jacobians
over function fields of curves under the Tate conjecture for the surface,
with an additional boundary nonvanishing hypothesis for the sharp limit.
For results on twist families using Sato--Tate, see
Kim \cite[Theorems 1.2--1.4]{Kim}.

The reduction for general fibrations is due to HPW. Their
Theorem~1.2 relates the combined formula to the two divisor pole
formulas for $\cX$ and $Y$. Their Corollary~1.3 and Remark~1.4(4)
explain which additional input separates the two conclusions.
We retain their point count and Shioda--Tate argument
\cite[Propositions 2.2 and 2.6, (4.9)]{HPW}. We organize it as a
filtration on $H^2(\cX_{\bk})(1)$. After removing the base and the extra
vertical divisors, restriction to the generic fiber gives a quotient
accounting for $u_{2,v}$. Its kernel accounts for $u_{1,v}$. In
particular both traces can be treated with the same weight and over
the same coefficient field.

Two recent inputs are important. We use Goel's number-field
dyadic comparison \cite[Corollary 3.5]{Goel}, coming from
\cite[Theorem 15.3]{ZP}, to identify finite Galois constituents with
divisors. We use the prime estimates and pole theorem obtained by
OpenAI using synthetic arithmetic cohomology
\cite[Theorems 9.2 and 9.7]{OAI} to pass from these representations to
the two sums and the continued series. Only \eqref{eq:raw} and the
related product calculation use the central order of the $L$-function
of $B$. In particular the sharp estimate in \eqref{eq:sharp} comes
directly from a prime estimate. No Tauberian converse for signed
coefficients is needed.

\section{From two representations to prime sums}\label{sec:analytic}

Let $G_F$ denote the absolute Galois group of a field $F$.
The Tate twist $(1)$ multiplies arithmetic Frobenius eigenvalues at $v$
by $q_v$. We first state the geometric assertion in the precise form
needed for the prime estimates.

\begin{proposition}[Two subquotients]\label[proposition]{prop:bridge}
There are semisimple subquotients $P_1,P_2$ of
$H^2_{\et}(\cX_{\bk},\Q_2(1))$ as $G_k$-representations with the
following properties. Set $W_i=P_i^\vee$.
\begin{enumerate}
\item For every finite Galois extension $l/k$, as $\Gamma$-modules,
\begin{equation}\label{eq:fixed}
 P_i^{G_l}\simeq M_i(l)\otimes_\Q\Q_2 .
\end{equation}
\item Outside a fixed finite set,
$\det(T-\sigma_v\mid W_i(1))\in\Z[T]$, and all roots have
absolute value $q_v$ in every complex embedding.
\item For $j\ge1$ define $u_{i,v,j}$ by \eqref{eq:avg}--\eqref{eq:coeff}
over $\F_{q_v^j}$, using $F_v^j$ and replacing $q_v$ by $q_v^j$ throughout.
Then, uniformly in $v\notin S$ and $j\ge1$,
\begin{equation}\label{eq:local}
 u_{i,v,j}=\Tr(\sigma_v^j\mid W_i)+O(q_v^{-j/2}).
\end{equation}
\end{enumerate}
\end{proposition}

We prove (i) in \cref{sec:geo} and (ii)--(iii) in \cref{sec:counts}.
The integrality assertion deserves attention. The polynomials of a
subquotient over $\Q_2$ need not a priori have rational coefficients.
Our proof identifies a factor by its weight in a rational function over
a finite field.

\begin{lemma}[Normalized traces]\label[lemma]{lem:trace}
Let $W$ be a continuous finite-dimensional semisimple $\Q_2$-representation
of $G_k$, unramified off $S$. Suppose that for some integer $a\ge0$ the
arithmetic Frobenius polynomials of $D=W(a)$ belong to $\Z[T]$ off $S$
and their roots have modulus $q_v^a$ in every complex embedding. Then
\eqref{eq:sharp}--\eqref{eq:series} hold for $\Tr(\sigma_v\mid W)$ in
place of $u_{i,v}$, with constant $\avg{b,W^{G_l}}$.
\end{lemma}

\begin{proof}
We spell out the use of \cite[Definition 9.1, Theorems 9.2 and 9.7]{OAI}.
The hypotheses in its \S9.1 hold with coefficient field $\Q$, prime $2$,
$w=2a$ and $\alpha=a$. The trace on $W$ is the sum of the arithmetic
roots on $D$ divided by $q_v^a$, hence a polynomial in the normalized
coefficients. With the finite quotient $\Gamma$, (9.2) and (9.3) of
that paper give \eqref{eq:sharp} and \eqref{eq:smooth} with the same
mean $\mu$. In (9.2) choose the loss $\eps$ smaller than its positive
saving. We identify $\mu$ by a residue computation.

By linearity take $b=\overline{\chi_\pi}$ for an irreducible $\pi$ of
$\Gamma$. Choose a number field of definition of $\pi$ and the
$2$-adic realization $\pi_2$ matching the chosen complex embedding.
The local factor of $L^S(D,\pi,a+s)$ in the convention of
\cite{OAI} is
\[
 \det(1-q_v^{-s}\sigma_v\mid W\otimes\pi_2^\vee)^{-1}.
\]
By \cite[Theorem 9.2]{OAI} this product has no zeros on $\halfplane$,
and its only possible pole there is at $1$ with order
\[
 h=\dim\Hom_{G_k}(\pi_2,W)
   =\dim\Hom_\Gamma(\pi_2,W^{G_l})=\avg{b,W^{G_l}} .
\]
The Hom spaces here use extended scalars. For $\Re s>1$ its negative
logarithmic derivative is
\begin{equation}\label{eq:ld}
 \sum_v\sum_{j\ge1}
 \Tr(\sigma_v^j\mid W)\overline{\chi_\pi(g_v^j)}
                    \frac{\log q_v}{q_v^{js}} .
\end{equation}
The part with $j\ge2$ converges normally on $\halfplane$, since the
traces are bounded independently of $v,j$. This proves the continuation
in \eqref{eq:series}. If $S_b(x)$ denotes the sharp sum, the $j=1$
part equals $s\int_1^\infty S_b(x)x^{-s-1}\,dx$. Inserting
$S_b(x)=\mu x+O(x^{1-\delta})$ gives residue $\mu$, so $\mu=h$.
Taking the minimum over the finitely many irreducible characters gives
a common positive saving.
\end{proof}

\begin{proof}[Proof of \cref{thm:main} assuming \cref{prop:bridge}]
Apply \cref{lem:trace} with $a=1$. By semisimplicity the invariants
of the dual under $G_l$ are dual to the invariants. Indeed $G_l$ is
normal, so on each simple $G_k$-summand its invariants, as well as its
coinvariants, are either zero or the entire summand. The character of
a rational finite group representation agrees with that of its dual.
Thus \eqref{eq:fixed} gives precisely $h_i$.

The error in \eqref{eq:local} for $j=1$ contributes a normally
convergent series on $\halfplane$, $O(x^{1/2}\log x)$ to the sharp sum
and $O_\psi(x^{-1/2}\log x)$ to the smooth sum. For the last estimate
$q_v$ is comparable to $x$ on the support. These bounds follow already
by counting at most $[k:\Q]$ places of each given norm. Shrinking
$\delta$ if necessary proves the assertion.
\end{proof}

\paragraph{An explicit saving.}
Let $b_2(\cX)=\dim H^2_{\et}(\cX_{\bk},\Q_2)$. In \eqref{eq:sharp}
for the two original averages, one may take any
\begin{equation}\label{eq:delta}
 0<\delta<\frac{1}{2+[k:\Q]^2|\Gamma|\,b_2(\cX)^2}.
\end{equation}
Here are the parameters in the prime estimate. Apply
\cite[Proposition 2.6 and Corollary 2.8]{OAI} to $D=W_i(1)$ over
$\Q_2$, with growth exponent $\alpha=1$ and class function $b$.
The finite character of Definition~2.5 there is the trace on
$W_i^{G_l}$. The complementary summand has dimension at most
$b_2(\cX)$, so the parameter $R$ of Proposition~2.6 is at most
$[k:\Q]^2|\Gamma|\,b_2(\cX)^2$, using the coefficient field $\Q$.
The sharp sum $E(x)$ of the remainder before division by $q_v$ is
$O_\eps(x^{2-1/U+\eps})$ with $U=\max(2+R/2,1+R)\le 2+R$.
After division the corresponding sum is
\[
 \frac{E(x)}{x}+\int_1^x\frac{E(t)}{t^2}\,dt
    =O_\eps(x^{1-1/U+\eps}).
\]
The finite class function left after normalization has sharp
error $O_\eps(x^{1/2+\eps})$ by the assertion after
\cite[(2.6)]{OAI}, which applies Corollary~2.8 there with $P=2$ and
$\beta=0$.
This proves \eqref{eq:delta}, including the local error above.

A useful feature of using two actual representations is that their
tensor products retain the required integrality.

\begin{corollary}[Mixed moments]\label[corollary]{cor:moments}
For fixed nonnegative integers $e_1,e_2$, the three formulas of
\cref{thm:main} hold for $u_{1,v}^{e_1}u_{2,v}^{e_2}$ with constant
\[
 \avg{b,\big(W_1^{\otimes e_1}\otimes W_2^{\otimes e_2}\big)^{G_l}} .
\]
\end{corollary}
\begin{proof}
The Zariski closure on $W_1\oplus W_2$ has reductive identity component
by semisimplicity. Thus the tensor representation is semisimple in
characteristic zero. With $a=e_1+e_2$ its twisted roots are products
of roots from \cref{prop:bridge}(ii), counted with multiplicities.
They are algebraic integers of modulus $q_v^a$ and the multiset is
Galois stable. Apply \cref{lem:trace} and multiply out \eqref{eq:local}
using boundedness. Both zeroth powers together give the trivial
representation.
\end{proof}

The invariant space in this corollary is taken \emph{after} forming the
tensor product. Higher moments can detect constituents invisible in
either of the two means.

\section{The filtration on second cohomology}\label{sec:geo}

Write $K_0=K\bk$ and $N=G_{K_0}\triangleleft G_K$, using compatible
algebraic closures. Since $K/k$ is regular, $G_K/N=G_k$.
Choose a dense open $U\subset Y$ on which $f$ is smooth with
geometrically integral fibers. We may shrink it so that its complement
$\Delta$ is a divisor, taken with the reduced structure. Put
$\cV=f^{-1}(U)$, and let $\mathcal D$ and $\mathcal E$ be the finite
sets of geometric prime divisors in $\Delta$ and in
$\cX\setminus\cV$, respectively. Flatness and the dimension formula
imply that every vertical prime divisor maps onto a prime divisor on
the base. Define the rational $G_k$-module
\begin{equation}\label{eq:boundary}
 L=\Q[\mathcal E]/f^*\Q[\mathcal D],\qquad
 f^*D=\sum_{E\mapsto D} m_E E,
\end{equation}
where $m_E$ is the multiplicity in the pullback of $D$. The pullback
is injective, since the sums have disjoint, nonempty supports.
Shrinking $U$ adds one generator on each side for each new geometric
prime divisor removed from the base and leaves $L$ unchanged.

For a smooth projective variety $Z$ write $T(Z)=H^2_{\et}(Z_{\bar F},
\Q_2(1))$ over its field of definition $F$. The map whose kernel and
image we will use is
\begin{equation}\label{eq:restrict}
 T(\cX)\longrightarrow T(X)^N .
\end{equation}
Here the left side is over $k$, the right side over $K$ with its
residual $G_k$-action. We first compute the algebraic classes involved
in this map.

\subsection{Vertical classes and the constant part}

For an abelian group $A$, write $A_\Q=A\otimes_\Z\Q$.
All divisor calculations in this subsection take place after extension
of constants to $\bk$, with the action of $G_k$ retained. Let
$V_{\rm alg}\subset\NS(\cX_{\bk})_\Q$ be the span of the vertical
divisor classes. The following form of the Shioda--Tate calculation
keeps the restriction map canonical, without a choice of horizontal
lifts. Compare \cite[Propositions 2.2 and 2.6]{HPW} and the argument
for an abelian generic fiber in \cite[Lemma 3.10]{EKQ}.

\begin{lemma}\label[lemma]{lem:pic}
Up to isogeny there is an exact sequence over $k$
\begin{equation}\label{eq:pic}
 0\longrightarrow\Pic^0_{Y/k}\xrightarrow{f^*}
 \Pic^0_{\cX/k}\longrightarrow B\longrightarrow0 .
\end{equation}
There are exact sequences of rational $G_k$-modules
\begin{align}
 0&\longrightarrow\NS(Y_{\bk})_\Q\xrightarrow{f^*}
 V_{\rm alg}\longrightarrow L\longrightarrow0 ,
 \label{eq:vertical}\\
 0&\longrightarrow (C(K_0)/B(\bk))_\Q\longrightarrow
 \NS(\cX_{\bk})_\Q/V_{\rm alg}
 \longrightarrow\NS(X/K_0)_\Q\longrightarrow0 .
 \label{eq:horizontal}
\end{align}
\end{lemma}

\begin{proof}
We give details for a generic fiber without a rational point.
Restriction $\Pic(\cX_{\bk})\to\Pic(X_{K_0})$ is onto by taking
closures of divisors on the regular total space. Its kernel $D_f$ is
generated by vertical divisors. A rational function with vertical
divisor restricts to a unit on the proper geometrically integral generic
fiber, hence belongs to $K_0^\times$. Consequently the only principal
relations on vertical divisors are pulled back from the base. In
particular $f^*$ on $\Pic(Y_{\bk})$ is injective, and
\begin{equation}\label{eq:df}
 D_f/f^*\Pic(Y_{\bk})
       \simeq \Z[\mathcal E]/f^*\Z[\mathcal D].
\end{equation}
Indeed, outside $\Delta$ the pullback of a prime divisor is a single
prime divisor of multiplicity one. In \eqref{eq:df} the group on the
right is finitely generated, possibly with torsion.

Restriction on the Picard varieties factors by the universal property
of the trace through a $k$-map $\beta\colon\Pic^0_{\cX/k}\to B$.
The trace commutes with extension of constants and $\tau$ is an
injection by regularity and characteristic zero
\cite[Theorems 6.8 and 6.12]{Conrad}. We check surjectivity on
$\bk$-points. For a smooth projective geometrically integral variety
$Z/F$, the map from line bundles to $\Pic_{Z/F}(F)$ is injective,
with cokernel killed by the degree of any closed point. Indeed over
the residue field of that point there is a rational point and hence
a rigidification of the Picard functor. Taking the norm of a
representing line bundle gives the asserted multiple over $F$.
In our case $B(\bk)$ is divisible, so its entire image in $C(K_0)$
is represented by line bundles on $X_{K_0}$. Lift these line bundles
to $\cX_{\bk}$. The quotient of $B(\bk)$ by the image of $\beta$ on
$\bk$-points is therefore a subquotient of the finitely generated
$\NS(\cX_{\bk})$. Being divisible as well, this quotient is zero.

The kernel of $\beta$ on $\bk$-points is
$D_f\cap\Pic^0_{\cX/k}(\bk)$. Modulo $f^*\Pic^0_{Y/k}(\bk)$ it is
finitely generated by \eqref{eq:df} and finite generation of
$\NS(Y_{\bk})$. The quotient of $\ker(\beta)^0(\bk)$ by
$f^*\Pic^0_{Y/k}(\bk)$ is therefore both finitely generated and
divisible, hence zero.
This proves \eqref{eq:pic}. In particular, on passing to rational
coefficients, the intersection of $D_f$ with the algebraically trivial
classes is exactly the pullback of the algebraically trivial classes
on $Y$. Equation \eqref{eq:df} now gives \eqref{eq:vertical}.

Finally the kernel of $\Pic(X_{K_0})_\Q\to\NS(X/K_0)_\Q$ is
$C(K_0)_\Q$ by the same norm argument. Restriction carries the
algebraically trivial classes of the total space onto $B(\bk)_\Q$.
Quotienting by those classes and by $D_f$ gives
\eqref{eq:horizontal}.
\end{proof}

For later use, Kummer theory identifies
$H^1_{\et}(Z_{\bk},\Q_2(1))$ with the rational Tate module of
$\Pic^0_{Z/k}$ for $Z$ smooth projective over $k$. A polarization
identifies an abelian variety with its dual up to isogeny. Thus
\eqref{eq:pic} implies, for every $v\notin S$ and $j\ge1$,
\begin{equation}\label{eq:degone}
 a_{v,j}(\cX)=a_{v,j}(Y)+a_{v,j}(B),
\end{equation}
where the subscript $v,j$ denotes the trace of $F_v^j$.

\subsection{Finite Galois constituents}

For a $G_k$-representation $T$ let $T_{\fin}$ be the union of its
subspaces fixed by open subgroups. In finite dimension this subspace
has finite image, by taking a common open normal subgroup fixing a
basis. On semisimple representations the operation $T\mapsto T_{\fin}$
is exact, since every short exact sequence splits.

\begin{lemma}[Divisors over number fields]\label[lemma]{lem:div}
If $Z/k$ is smooth projective and geometrically integral, $T(Z)$ is
semisimple and the cycle map identifies
\[
 T(Z)_{\fin}=\NS(Z_{\bk})\otimes_\Z\Q_2 .
\]
\end{lemma}

\begin{proof}
Embed $\bk$ in $\C$. Apply \cite[Corollary 3.5]{Goel} to the pure
cohomology motive $H^2(Z)(1)$. In the comparison of Betti and
$2$-adic realizations, the identity component of the Zariski closure of the Galois
action, including the cyclotomic coordinate, is the scalar extension
of the Mumford--Tate group with its Tate coordinate. We recall why the
hypotheses of the underlying comparison
\cite[Definitions 6.4, 6.5, 6.7 and Theorem 15.3]{ZP} suffice even directly
in this degree.

For $\dim Z\ge2$ take a smooth geometrically connected complete
intersection surface $S_0$ in $Z$ (use $Z$ itself in dimension two)
and a smooth geometrically connected ample hyperplane section
$H\subset S_0$, over $k$ by Bertini. In all three realizations, Betti,
de Rham and $2$-adic, there is a compatible injection
\[
 H^2(Z)(1)\longrightarrow H^2(S_0\setminus H)(1)\oplus\Q(0),
 \qquad c\longmapsto
 \big(c|_{S_0\setminus H},\deg(c|_{S_0}\cdot H)\big).
\]
Weak Lefschetz gives injectivity on restriction to $S_0$. The Gysin
sequence gives the line spanned by $[H]$ as the kernel of further
restriction, and $H^2$ as an intersection number is positive.
The open surface is smooth affine with a smooth projective
compactification and smooth boundary. Its top cohomology is a generator
in \cite[Definition 6.7]{ZP} with the unit on a point as anchor.
The indicated subobject and a Tate summand therefore meet the
presentation requirement. On a point the geometric level is trivial.
After a finite extension we may stabilize the comparison lattice at $2$,
kill the action modulo $4$ and include $\sqrt{-1}$ as in
\cite[p.~134]{ZP}. Such an extension preserves the identity component.
For curves $T(Z)$ is the trivial line, and for points it is zero.

The Hodge structure is polarizable and pure, so its Mumford--Tate
group is reductive. Complete reducibility on the identity component
and averaging a splitting over the component group give semisimplicity.
A vector has finite orbit exactly when the identity component fixes it.
Taking invariants commutes with scalar extension. In the Betti
realization these invariants are the rational classes of type $(0,0)$
after twisting, hence the divisor classes by the Lefschetz $(1,1)$
theorem. Indeed the exponential sequence realizes an integral class
in the kernel of the map to $H^2(Z_\C,\mathcal O)$ as a first Chern
class, and GAGA makes the line bundle algebraic. One clears
denominators for a rational class. The geometric N\'eron--Severi
group is unchanged on extending algebraically closed fields, as seen
from the components of the Picard scheme. The compatibility of cycle
maps with comparison proves the claim.
\end{proof}

\subsection{Restriction to the generic fiber}

\begin{lemma}\label[lemma]{lem:cycles}
The map \eqref{eq:restrict} is surjective, and the natural map from
invariants to coinvariants $T(X)^N\to T(X)_N$ is an isomorphism.
\end{lemma}

\begin{proof}
The restriction of $T(X)$ to $N$ factors through the geometric
fundamental group of $U$, onto which $N$ surjects by normality.
Over $\C$ apply Deligne's global invariant cycle and semisimplicity
theorems to $\cV\to U$ with smooth projective compactification
$\cX$ of $\cV$ \cite[Theorems 4.1.1(ii), 4.2.6 and Proposition 4.2.5]{HodgeII},
\cite[Theorems 1.2.2 and 1.5.3]{dC}. The morphism is projective since
$\cX$ is projective and $Y$ separated. Restriction from $\cX$ onto
the monodromy invariants in a smooth fiber is surjective, and the
monodromy representation on that fiber is semisimple.

These assertions pass to $\Q_2$ by comparison. More explicitly, the
algebra spanned by the rational monodromy matrices is finite-dimensional
and semisimple by faithful semisimplicity, and stays semisimple under
scalar extension. The topological fundamental group is dense in the
geometric \'etale one, so invariant subspaces and invariant vectors agree.
Smooth proper base change identifies the stalk with the geometric
generic stalk along an \'etale path. See
\cite[Remark 3.3(c), Theorems 3.4, 20.2, 21.1 and 21.3]{MilneEC}
for the comparison and base change results. The restriction map
itself is defined by the generic fiber over $K$, hence is
$G_k$-equivariant with the indicated target. On a semisimple
$N$-representation, projection onto coinvariants restricts to an
isomorphism on the invariants.
\end{proof}

Define subspaces of $T(\cX)$ by
\begin{align*}
 R&=\ker\big(T(\cX)\longrightarrow T(X)^N\big),\\
 V&=f^*T(Y)+\big(V_{\rm alg}\otimes_\Q\Q_2\big)\ \subseteq R,
\end{align*}
using cycle classes for the inclusion. Set
\begin{equation}\label{eq:pieces}
 P_1=R/V,\qquad P_2=T(\cX)/R\simeq T(X)^N .
\end{equation}
All these spaces are semisimple over $G_k$ by \cref{lem:div}.
The pullback of $T(Y)$ is injective. Indeed cup product with the
$d$-th power of an ample class on $\cX$ followed by proper
pushforward gives, on the pullback, multiplication by the positive
degree on $X$. Its intersection with $V_{\rm alg}\otimes\Q_2$ is
exactly $f^*\NS(Y_{\bk})\otimes\Q_2$ by \cref{lem:div}, since
$V_{\rm alg}$ has finite image. Thus
\begin{equation}\label{eq:V}
 0\longrightarrow T(Y)\xrightarrow{f^*}V
     \longrightarrow L\otimes_\Q\Q_2\longrightarrow0 .
\end{equation}

\begin{proof}[Proof of \cref{prop:bridge}(i)]
Exactness of the finite-image part shows that $(P_2)_{\fin}$ is
the image of the geometric divisor classes on $\cX$. This image is
$\NS(X/K_0)\otimes\Q_2$, by divisor closure and injectivity of the
geometric Chern class on the rational N\'eron--Severi group (Kummer
theory). In particular this argument requires the comparison in
\cref{lem:div} only over a number field. The kernel on the geometric
divisor classes, modulo $V_{\fin}=V_{\rm alg}\otimes\Q_2$, gives
$(P_1)_{\fin}$. By \eqref{eq:horizontal} it is
$(C(K_0)/B(\bk))\otimes\Q_2$.

For $G_l$-invariants, first work over $\Q$. After clearing denominators
we can represent a fixed rational class by a point $P\in C(Kl')$
for a finite Galois extension $l'/l$ in $\bk$. Since $K/k$ is regular,
$(Kl')^{\Gal(l'/l)}=Kl$. The sum of the conjugates of $P$ is a
$Kl$-point whose class is $[l':l]$ times that of $P$ in the rational
quotient. Dividing by this degree effects descent.
The intersection of $C(Kl)$ with $B(\bk)$ is $B(l)$ by injectivity of
the trace. Likewise the norm of a divisor descends an invariant class
after multiplication by the degree. This proves the two assertions
over $\Q$, compatibly with the $\Gamma$-action. Extension of scalars
commutes with invariants under the finite image of $G_l$. Finite generation of the
point quotient also follows from Lang--N\'eron
\cite[Theorem 7.1]{Conrad}.
\end{proof}

\section{Recovering the two traces}\label{sec:counts}

Fix $v\notin S$, write $q=q_v$, let $j\ge1$ and put $Q=q^j$.
We write $A_{v,j},B_{v,j}$ for the averages over $\F_Q$ and
$a_{v,j},b_{v,j}$ for the individual traces. All error constants in
this section are uniform in $v$ and $j$.

\subsection{The contribution of the boundary}

Spread out the morphism and the open sets of \cref{sec:geo} over
$\mathcal O_{k,S}$. After enlarging $S$, smoothness and geometric
integrality hold on the indicated smooth loci. The ranks of all the
cohomology groups of the geometric fibers are bounded uniformly.
Indeed proper base change identifies them with stalks of the
constructible sheaves $R^i f_*\Q_2$ on the model, with $0\le i\le 2d$.
The same finiteness argument works for each of the fixed boundary
schemes. We use the usual finiteness and base change statements for
compact supports as in \cite[\S\S17--20]{MilneEC} and
\cite[proof of Theorem 9.18, p.~82]{OAI}. In particular for a structural
map $g$ to $\Spec\mathcal O_{k,S}$ the finitely many $R^i g_!$ with the
coefficients used below are lisse after enlarging $S$, and specialize
to compactly supported cohomology. One can first make the direct images
of the reduction of a stable lattice modulo $2$ lisse. The coefficient
sequences give lissity at all finite levels on the same open, and
base change at finite levels passes to the limit by finiteness.

Deligne's weight bound \cite[Theorem 3.3.1 and Corollary 3.3.4]{WeilII}
gives $|a_{v,j}(\cX_y)|\ll Q^{1/2}$ and
$|b_{v,j}(\cX_y)|\ll Q$ even for singular fibers.
Since $\#\Delta_v(\F_Q)\ll Q^{m-1}$, dropping the boundary changes
$A_{v,j}$ and $B_{v,j}/Q$ by $O(Q^{-1/2})$ and $O(Q^{-1})$,
respectively. In particular, any convention satisfying the same bounds
on the discarded fibers gives the same conclusions of \cref{thm:main}.
This applies to the exceptional parameters in \eqref{eq:nagao}, since a
fixed Weierstrass equation agrees with the smooth family on a dense
open and a smooth projective elliptic surface model exists by resolving
the projective model in characteristic zero. Over a smooth curve a
dominant morphism from an integral surface is flat.

We also need the \emph{number of points} above the boundary. For a
fixed closed subset $Z$ of dimension at most $t$ let $\mathcal I_t(Z)$
be its geometric components of dimension $t$. Then
\begin{equation}\label{eq:boundarycount}
 \# Z_v(\F_Q)
 =Q^t\Tr(\sigma_v^j\mid\Q[\mathcal I_t(Z)])+O(Q^{t-1/2}).
\end{equation}
Indeed, after removing the intersections, the singular loci of the
reduced top components and all smaller components, the remaining
smooth pieces have top compactly supported cohomology one copy of
$\Q_2(-t)$ per component. The removed locus has dimension at most
$t-1$ and contributes nothing in degree $2t$ or $2t-1$. This gives
the permutation description of the top group by localization and
duality. Apply specialization, the trace formula and the weight bound
to the remaining degrees. Inversion of Frobenius preserves the
permutation trace. This proves \eqref{eq:boundarycount}, also for
$t=0$ with zero error. Applying it to $\Delta$ and
$\cX\setminus\cV$ gives
\begin{equation}\label{eq:extra}
 \#(\cX\setminus\cV)_v(\F_Q)-Q^d\#\Delta_v(\F_Q)
 =Q^{n-1}\Tr(\sigma_v^j\mid L)+O(Q^{n-3/2}).
\end{equation}
The multiplicities in \eqref{eq:boundary} affect the map of
permutation modules, while the character of its cokernel is just
the difference of their characters.

\subsection{The combined trace}

For a smooth projective geometrically integral $e$-fold $Z$,
$e\ge1$, over $\F_Q$, the first three terms of the point count are
\begin{equation}\label{eq:count}
 \# Z(\F_Q)=Q^e-a(Z)Q^{e-1}+b(Z)Q^{e-2}+O(Q^{e-3/2}).
\end{equation}
This follows from the trace formula, hard Lefschetz and purity
\cite[Theorem 1.6]{WeilI}, \cite[(1.4.5.1), Theorem 4.1.1]{WeilII}.
For a curve $b(Z)=Q$, giving the constant term $1$. For the smooth
fibers the sum of the Betti numbers uniformly bounds the error constant.

Sum \eqref{eq:count} over $U_v(\F_Q)$ and add the point count over
the boundary from \eqref{eq:extra}. Using the preceding estimates to
restore all parameters in the averages gives
\begin{align*}
 \#\cX_v(\F_Q)
 &= Q^d\#Y_v(\F_Q)\\
 &\quad+Q^{n-1}
 \left(-A_{v,j}+B_{v,j}/Q+\Tr(\sigma_v^j\mid L)\right)
     +O(Q^{n-3/2}).
\end{align*}
Apply \eqref{eq:count} to $\cX_v$ and $Y_v$, and use
\eqref{eq:degone}. The result is the identity of
\cite[(4.9)]{HPW} over all finite residue extensions,
\begin{equation}\label{eq:combined}
 u_{1,v,j}+u_{2,v,j}
 =\frac{b_{v,j}(\cX)-b_{v,j}(Y)}{Q}
       -\Tr(\sigma_v^j\mid L)+O(Q^{-1/2}).
\end{equation}
For $Z=\cX,Y$, the fraction $b_{v,j}(Z)/Q$ is the trace of $F_v^j$
on $T(Z)$, equivalently that of $\sigma_v^j$ on $T(Z)^\vee$.
By \eqref{eq:pieces} and \eqref{eq:V} the main term of
\eqref{eq:combined} is therefore $\Tr(\sigma_v^j\mid W_1\oplus W_2)$.
Here again $L$ and $L^\vee$ have the same character.

\subsection{Separating the second trace and its polynomial}

On $U$ let $\cH=R^2(f|_{\cV})_*\Q_2$, and put
$H_i=H^i_c(U_{\bk},\cH)$. By Poincar\'e duality
\cite[Theorem 24.1]{MilneEC}, the top group is
\begin{equation}\label{eq:top}
 H_{2m}=H^0(U_{\bk},\cH^\vee)^\vee(-m)
       \simeq T(X)_N(-m-1)\simeq P_2(-m-1).
\end{equation}
The last isomorphism uses \cref{lem:cycles}. In particular, passing
from coinvariants to invariants at this step uses geometric
semisimplicity. The sheaf on the good reduction of $U$ is pure of
weight two. The trace formula and the boundary bound now give
\begin{align}
 u_{2,v,j}
 &=Q^{-m-1}\sum_{i=0}^{2m}(-1)^i\Tr(F_v^j\mid H_i)+O(Q^{-1})
 \notag\\
 &=\Tr(\sigma_v^j\mid W_2)+O(Q^{-1/2}). \label{eq:second}
\end{align}
Indeed the weights for $i<2m$ are at most $i+2\le2m+1$.
Subtracting \eqref{eq:second} from \eqref{eq:combined} proves
\eqref{eq:local} for the first coordinate as well.

It remains to verify the coefficient field required in
\cref{lem:trace}. At a fixed good $v$ consider the finite-field
identity
\begin{equation}\label{eq:FqL}
 \prod_{y\in|U_v|}\det(1-t^{\deg y}F_y\mid\cH_{\bar y})^{-1}
    =\prod_{i=0}^{2m}\det(1-tF_v\mid H_i)^{(-1)^{i+1}} .
\end{equation}
Here $|U_v|$ denotes all closed points, and $\deg y$ is relative to
$\kappa(v)$. The left side lies in $\Z[[t]]$ by
\cite[Theorem 1.6]{WeilI}. The right side is rational over $\Q_2$,
hence rational over $\Q$. To see the descent, bound the numerator and
denominator degrees by those of a presentation over $\Q_2$ and fix
the constant term of the denominator to be one. Vanishing of the
tail after multiplication by the denominator is a consistent system
of rational linear equations in finitely many variables. It has a
finite subsystem with the same solutions, so has a rational solution.

Every eigenvalue of $F_v$ on $H_{2m}$ has modulus $q^{m+1}$ in every
embedding, by \eqref{eq:top} and the realization of $P_2$ as a quotient
of $T(\cX)$. All lower groups have strictly smaller weights. Thus the
reciprocal poles of this modulus in \eqref{eq:FqL} give exactly the
top eigenvalues with their multiplicities, with no cancellation.
Their multiset is stable under conjugation over $\Q$. This is the
top-degree argument in \cite[proof of Theorem 9.18]{OAI}. Division by
$q^m$ gives rationality of the characteristic polynomial on
$P_2(-1)$ for geometric Frobenius. These roots are algebraic integers
because $P_2(-1)$ is a quotient of $H^2_{\et}(\cX_{\bk},\Q_2)$.

For $P_1(-1)$, divide the Frobenius polynomial of $H^2(\cX_{\bk})$
by those of $H^2(Y_{\bk})$, $L\otimes\Q_2(-1)$ and $P_2(-1)$,
using \eqref{eq:V} and \eqref{eq:pieces}. The exact divisions over
$\Q_2$ are exact over $\Q$, and all remaining roots are again Weil
integers of modulus $q$. Duality changes geometric to arithmetic
Frobenius with the same eigenvalues. This gives precisely
\cref{prop:bridge}(ii) and completes the proof of \cref{thm:main}.

\subsection{Dimension zero and the field of constants}\label{sec:constants}

If $d=0$, the generic fiber is $\Spec K$, and $f$ is finite
birational by properness and flatness of relative dimension zero.
Normality of $Y$ makes it an isomorphism, so both sides vanish.
If $m=0$ and $Y$ is geometrically integral, $Y=\Spec k$ and $C=B$.
The first coefficient vanishes by Kummer theory and polarization.
For the second, use $P_2=T(\cX)$ and apply \cref{lem:div,lem:trace}
with $W=P_2^\vee$ and $a=1$, using \cite[Theorem 1.6]{WeilI}.
This proves the same statements in these cases.

For the scalar formulas, replace geometric integrality of both
$\cX$ and $Y$ by connectedness and retain the other hypotheses. Let $k'$ be
the algebraic closure of $k$ in $K$. Then $Y$ is geometrically
integral over $k'$ by smoothness and regularity of $K/k'$.
The $k'$-structure comes from $\Gamma(Y,\mathcal O_Y)=k'$ by
properness and normality. The total space is also geometrically
integral over $k'$ by geometric integrality of the generic fiber and
flatness. Write $B'=\operatorname{Tr}_{K/k'}C$.
The functor on abelian varieties $A/k$ given by
$A\mapsto\Hom_K(A_K,C)$ is represented by
$B=\operatorname{Res}_{k'/k} B'$ by adjunction. We use this convention
for the constant part. The induced map on $B(k)=B'(k')$ is injective
although the map on varieties over $K$ need not be.

Away from finitely many places, the $\kappa(v)$-points on the base
are the disjoint union of the $\kappa(w)$-points for $w\mid v$ with
residue degree one. The same sum gives $a_v(B)$, since Frobenius
permutes the factors in the Weil restriction and only fixed labels
contribute to the trace. Writing $u^{(k')}_{i,w}$ for the coefficients
of the $k'$-fibration, we get
\[
 u_{i,v}=\sum_{\substack{w\mid v\\{}[\kappa(w):\kappa(v)]=1}}u^{(k')}_{i,w}.
\]
The quantities on the right are bounded. Omitted $w$ have norms
$q_v^a$ with $a\ge2$. Their series converge absolutely on $\halfplane$,
their sharp sums are $O(\sqrt x\log x)$, and their smooth sums are
$O_\psi(x^{-1/2}\log x)$. This proves \eqref{eq:sharp}--\eqref{eq:series}
with $b=1$ and the same $r,\rho$ over $K$. The point-count denominator
in \cref{thm:changes} is restricted to geometrically integral bases,
since on other bases it can vanish at infinitely many places.

\section{Two normalization formulas}\label{sec:normal}

Throughout this section $Y$ is geometrically integral and $m\ge1$.
In both computations the term to retain comes from the constant
part of $C$. The denominator change pairs it with the base. The
unreduced series pairs it with itself through the second power of
Frobenius.

\subsection{Dividing by the number of parameters}

Let $D_v=\#Y_v(\kappa(v))/q_v^m$ and put
$A'_v=A_v/D_v$, $B'_v=B_v/D_v$. Define
$u'_{1,v}=a_v(B)-A'_v$ and $u'_{2,v}=B'_v/q_v$.
The assertion that this change preserves the first mean occurs in
\cite[Remark 2.3]{HP} and \cite[Remark 1.7]{HPW}. The following
calculation isolates the term needed in that comparison.

\begin{proof}[Proof of \cref{thm:changes}(i)]
By \eqref{eq:count}, and the identification of $H^1(Y)$ with
$H^1(J)$ via Kummer theory and duality,
\[
 D_v=1-\frac{a_v(J)}{q_v}+O(q_v^{-1}),\qquad
 D_v^{-1}=1+\frac{a_v(J)}{q_v}+O(q_v^{-1}).
\]
This uses no rational point of $Y$, since $J$ is dual to
$\Pic^0_{Y/k}$. In particular $D_v$ is positive outside a finite set.
As $A_v=a_v(B)-u_{1,v}$ and $u_{1,v}$ is bounded,
\begin{equation}\label{eq:cross}
 u'_{1,v}=u_{1,v}-\frac{a_v(J)a_v(B)}{q_v}+O(q_v^{-1/2}),
 \qquad u'_{2,v}=u_{2,v}+O(q_v^{-1/2}).
\end{equation}
The correction can be of order one.

By \cite[Theorem 10.2, first row]{OAI}, the normalized product of the
two traces, weighted by $b(g_v)$, has the estimates
\eqref{eq:sharp} and \eqref{eq:smooth} with constant
\[
 \int_{G_k} b(g|_l)\Tr\big(g\mid\Hom^0_{\bk}(J_{\bk},B_{\bk})\big)\,dg
     =\avg{b,\Hom^0_l(J_l,B_l)} .
\]
Here $dg$ is probability Haar measure. Averaging first on $G_l$
projects onto homomorphisms over $l$. For $b=\overline{\chi_\pi}$,
\cite[Corollary 10.3]{OAI} gives the same multiplicity as the
pole order at $s=1$ for the corresponding tensor $L$-function in
variable $1+s$, with no other zeros or poles on $\halfplane$.
At a good place the dual of the tensor of the two covariant Tate
modules is used with geometric Frobenius, hence the first term of
the negative logarithmic derivative is
$b(g_v)a_v(J)a_v(B)(\log q_v)q_v^{-1-s}$. Higher powers converge
normally on $\halfplane$ as in \eqref{eq:ld}. Finite omitted factors
are harmless there by \cite[Lemma 3.3]{OAI} in degree two.
Linearity gives the asserted analytic correction for every $b$.
When either variety is zero the product of traces and the Hom space
vanish. Applying \eqref{eq:cross} proves the claim.
\end{proof}

\begin{example}[A lost section]\label[example]{ex:lost}
Let $E/\Q$ be an elliptic curve and consider the second projection
$E\times E\to E$. Here $J=B=E$ and $C=E_K$ via the principal
polarization. A rational map $E\dashrightarrow E$ extends to a
morphism, necessarily of the form $x\mapsto\phi(x)+P$ for a group
homomorphism $\phi$ \cite[Chapter I, Corollary 1.2]{MilneAV}.
Consequently
\[
 E(\Q(E))/E(\Q)=\End_\Q(E),\qquad r=1 .
\]
Indeed differentiation at the origin injects $\End^0_\Q(E)$ into
$\Q$ since a nonzero endomorphism is separable, and the scalars
already give $\Q$. At every good prime, with $a_p=a_p(E)$,
\[
 u_{1,p}=\frac{a_p^2-a_p}{p},\qquad u'_{1,p}=0.
\]
Thus the failure of the point-count denominator to recover $r$ is
independent of any analytic theorem. For example, for $y^2=x^3-x$
the point counts at $5,7,13$ are all $8$, including infinity. The
original coefficients are $6/5,0,30/13$, respectively.

The same curve illustrates the class restriction. Over $l=\Q(i)$,
the automorphism $(x,y)\mapsto(-x,iy)$ has square $[-1]$.
Differentiation embeds $\End^0_l(E_l)$ into $l$, so this algebra is
$\Q(i)$, with complex conjugation acting on its coefficients.
Thus $M_1(l)$ has character $2$ at the identity and $0$ at
conjugation. By \cref{thm:main} the sums of $u_{1,p}\log p$
over $p\le x$ in the classes $1$ and $3$ modulo $4$ have main terms
$x$ and $0$, respectively. In fact for $p\equiv3\bmod4$ the terms
vanish individually, by pairing $x$ with $-x$ in the quadratic
character sum for $a_p$.
\end{example}

\subsection{Omitting the constant trace}

For a single elliptic curve, Nagao already singled out the contribution
of prime squares in \cite[p.~213]{Nagao94}. Kim and Murty
\cite[(4.12) and Corollary 10]{KM} discuss the corresponding shift for
a logarithmically weighted limit. For an arbitrary constant abelian
variety the relevant number is determined by the two eigenspaces of
Rosati. The expansion in \cite[pp.~279--280]{HP} separates the square
term, but the subsequent residue comparison requires its contribution
at the boundary. The same issue arises in
\cite[Remark 1.6, (1.11)]{HPW}.

\begin{proof}[Proof of \cref{thm:changes}(ii)]
It suffices to compute the series for $-a_v(B)$, since the other
summand is $u_{1,v}$. Assume $B\ne0$. Let $L^S(B,s)$ be the
incomplete Hasse--Weil $L$-function using geometric Frobenius on
$H^1$. For $\Re s>3/2$ its Euler product gives
\begin{align}
 \sum_v\frac{-a_v(B)\log q_v}{q_v^s}
 &=\frac{(L^S)'(B,s)}{L^S(B,s)} + R_2(s)+R_{\ge3}(s),\label{eq:square}\\
 R_2(s)&=\sum_v\frac{a_{v,2}(B)\log q_v}{q_v^{2s}},\qquad
 R_{\ge3}(s)=\sum_v\sum_{j\ge3}
      \frac{a_{v,j}(B)\log q_v}{q_v^{js}} .\notag
\end{align}
The last series converges normally on $\Re s>5/6$, since
$|a_{v,j}(B)|\le 2\dim(B)q_v^{j/2}$. The logarithmic derivative has
residue $\rk B(k)$ by \cite[Theorem 1.1 and Lemma 3.3]{OAI}.
More precisely, after division by $(s-1)^{\rk B(k)}$ the incomplete
$L$-function is holomorphic and nonvanishing on $\Re s>1$ together
with a disk about $1$. We use only this local form of the central
order theorem.

By \cite[Corollary 10.6]{OAI} the function
\[
 G(z)=\sum_v a_{v,2}(B)q_v^{-2-z}+\tau_B\log\zeta_k(1+z)
\]
defined initially on $\Re z>0$ extends holomorphically to
$\Re z>-1/2$. Deleting finitely many terms in the sum changes it by
an entire function. Differentiating in $z$ before substituting
$z=2s-2$ gives
\[
 R_2(s)=-G'(2s-2)+\tau_B\,\frac{\zeta_k'}{\zeta_k}(2s-1)
        =-\frac{\tau_B}{2(s-1)}+O(1)
        \quad(s\to1).
\]
The sign comes from the pole of $\zeta_k$ and the factor $1/2$ from
the change of variable. The same holomorphy for every polarization
shows that $\tau_B$ is independent of that choice. Adding the residue
$r$ from \cref{thm:main} to \eqref{eq:square} gives \eqref{eq:raw},
since $r+\rk B(k)=\rk C(K)$. If $B=0$, \eqref{eq:raw} is
\cref{thm:main} itself.
\end{proof}

\subsection{Rational points versus all closed points}\label{sec:product}

The missing term can be located directly in an Euler product. For a
closed point $y$ of $Y_v$ let $F_y$ be geometric Frobenius over its
residue field and put
\[
 P_y(T)=\det(1-TF_y\mid H^1_c(\cX_{\bar y},\Q_2)).
\]
Compare the two products, initially for $\Re s>3/2$,
\begin{align}
 L_{\rm rat}(m+s)&=\prod_v\prod_{y\in Y_v(\kappa(v))}
           P_y(q_v^{-m-s})^{-1},\label{eq:rat}\\
 L_{\rm all}(m+s)&=\prod_v\prod_{y\in |Y_v|}
           P_y(q_v^{-(m+s)\deg y})^{-1}.\label{eq:all}
\end{align}
The first is the degree-one product of \cite[(1.10)]{HPW} for $i=1$.
The second uses the closed-point indexing of
\cite[p.~22, (23)--(24)]{Tate}. Restricting the second product to the
smooth locus gives the usual product for a lisse sheaf. The factors
over $\Delta$ have an absolutely convergent logarithm for $\halfplane$,
since $\#\Delta_v(\F_{q_v^j})\ll q_v^{j(m-1)}$ and the traces there
are $O(q_v^{j/2})$.

\begin{proposition}\label[proposition]{prop:products}
At $s=1$ the logarithmic derivatives of \eqref{eq:rat} and
\eqref{eq:all} have respective residues
\[
 \rk C(K)-\tau_B/2,\qquad \rk C(K).
\]
The second product extends meromorphically across $1$. The first
admits such a single-valued continuation if and only if $\tau_B$ is
even. The continuations are from the right half-plane.
\end{proposition}

\begin{proof}
Write $\partial=\frac{d}{ds}$. In $\partial\log L_{\rm rat}(m+s)$,
the first term is the prime series in \eqref{eq:raw}. At each
place with $q=q_v$ all higher powers at the same rational points
have total absolute contribution bounded by a constant times
\[
 q^m(\log q)\sum_{j\ge2}q^{-j(m+\Re s-1/2)}
 \ll (\log q)\,q^{1-m-2\Re s}
\]
locally uniformly on $\halfplane$. This is summable for $m\ge1$.
In the second product a degree-$e$ closed point contributes $e$
geometric points to $\F_{q^j}$ when $e\mid j$, each with Frobenius
$F_y^{j/e}$. Consequently
\begin{equation}\label{eq:allpowers}
 \partial\log L_{\rm all}(m+s)
   =-\sum_v\sum_{j\ge1} A_{v,j}(\log q_v)q_v^{-js}.
\end{equation}
The expansions are absolutely convergent in the initial domain by
the point and weight bounds. By \eqref{eq:local},
$A_{v,j}=a_{v,j}(B)+O(1)$ uniformly, so the $j\ge2$ part of
\eqref{eq:allpowers} is $-R_2(s)$ plus a function holomorphic on
$\Re s>5/6$. It restores exactly $\tau_B/2$ to the residue.

Both logarithmic derivatives thus continue holomorphically on
$\Re s>1$ and with at most a simple pole at $1$. On that half-plane
integrate and exponentiate, fixing the value in the domain of absolute
convergence. Near $1$ the resulting function has the form
$(s-1)^h$ times a holomorphic unit, on the branch from the right,
where $h$ is the residue. Single-valued meromorphic extension is
equivalent to $h\in\Z$. The Rosati trace is an integer since
$\dagger^2=1$, proving the criterion.
\end{proof}

\begin{example}[A half-unit in the residue]\label[example]{ex:half}
Let $E/\Q$ be any elliptic curve and let $f$ be
$E\times\PP^1\to\PP^1$. Since every map $\PP^1\to E$ is constant,
$C(K)=E(\Q)$. Now
\[
 A_p=(1+p^{-1})a_p(E),\qquad u_{1,p}=-p^{-1}a_p(E).
\]
The reduced first series is holomorphic at $1$. Rosati fixes
$\End^0_\Q(E)=\Q$, so the residue of the unreduced series is
$\rk E(\Q)-1/2$. In particular \cite[(1.11)]{HPW}, read with the
product and prime series displayed there, differs from
\eqref{eq:raw} by $1/2$ in this example. The two main averages
\eqref{eq:coeff} are unaffected.
\end{example}

\section{Concluding remarks}\label{sec:end}
\begin{table}[ht]
\centering
\caption{Scalar answers at $s=1$ for the first trace, with $m\ge1$
and $Y$ geometrically integral. A sharp mean uses the weight
$(\log q_v)/x$ for $q_v\le x$.}
\label{tab:means}
\smallskip
\begin{tabular}{@{}lll@{}}
\toprule
Coefficient & Residue & Sharp mean \\
\midrule
$a_v(B)-A_v$ & $r$ & $r$\\
$a_v(B)-A'_v$ & $r-\dim_\Q\Hom_k^0(J,B)$ & $r-\dim_\Q\Hom_k^0(J,B)$ \\
$-A_v$ & $\rk C(K)-\tau_B/2$ & No general assertion \\
\bottomrule
\end{tabular}
\end{table}

The two constant families distinguish the operations in
\cref{tab:means}. The base $\PP^1$ has no Albanese contribution,
yet the prime-square term survives. On base $E$ the change of
denominator loses an entire rank even with the constant trace
subtracted. In general the two reduced denominators give the same
scalar answer exactly when $\Hom_k(J,B)=0$.

The geometric approximation \eqref{eq:local} loses only
$O(\sqrt{x}\log x)$ in a sharp sum. A sharp error
$O_\eps(x^{1/2+\eps})$ for the two normalized representation traces
would therefore give that error for the fibral averages as well.
The smooth estimate proved here does not by itself justify such a
passage with a varying cutoff. A further question is how the error
depends on the extension when the Frobenius restriction is allowed
to vary with $x$.

\section*{AI use and verification}
AI systems were used in developing the mathematical arguments, searching
and checking sources, drafting the text and reviewing the proofs.
Separate AI readers examined the arguments and their interfaces.
The comparison and prime trace theorems cited above are used as
literature results. Their hypotheses and the deductions made here were
checked against the specified versions. The full proofs of the cited
preprints were not independently reproduced. There is no claim of
independent human peer review or formal verification of this paper.

\bibliographystyle{alpha}
\bibliography{references}
\end{document}